\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,hmargin=.94in,vmargin=.85in,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,indentfirst,microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{calc}
\definecolor{rust}{RGB}{152,68,26}
\definecolor{navy}{RGB}{22,59,106}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=navy,
 pdfdisplaydoctitle=true,bookmarksnumbered=true,
 pdfauthor={Bo Ning},
 pdftitle={Counting long cycles in planar graphs of minimum degree five}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newenvironment{mainproof}[1]
  {\begin{proof}[Proof of Theorem~\ref{#1}]}
  {\end{proof}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\title{\vspace{-2.1em}Counting long cycles in planar graphs\\of minimum degree five\vspace{-10.95pt}}
\author{Bo Ning\thanks{Supported in part by NSFC 12371350.}\\[2pt]
  {\small College of Computer Science, Nankai University, Tianjin 300350, P.R. China}\\[-1pt]
  {\small\href{mailto:bo.ning@nankai.edu.cn}{\texttt{bo.ning@nankai.edu.cn}}}}
\date{}
\begin{document}
\begingroup
\renewcommand{\textasteriskcentered}{\ensuremath{\ast}}
\maketitle
\endgroup
\vspace{-3em}
\enlargethispage{8pt}
\begin{abstract}
Lo and Zamfirescu asked whether, in a $5$-connected planar
triangulation, the number of lengths represented by exponentially
many cycles tends to infinity with the order of the graph.
We prove that every $5$-connected planar graph of order $n$ has
at least $(5/3)^{n/400}$ cycles of length $n-i$ for every integer
$0\le i\le n/600$. In a $4$-connected planar graph of order $n$
and minimum degree at least five, every edge lies on
$2^{\Omega(\sqrt n)}$ cycles of each of $\Omega(\sqrt n)$ consecutive
lengths ending at $n$, and on cycles of at least $\ceil{3n/4}+1$
distinct lengths. For this class of graphs the two bounds answer
a question of Chen, Fan and Yu and confirm a conjecture of Mohar
and Shantanam, respectively.
\end{abstract}

\section{Introduction}
\begingroup
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}

All graphs are finite and, unless otherwise stated, simple.
We follow Bondy and Murty~\cite{BM} and write $n=v(G)$ and
$m=e(G)$ for the order and size of a graph $G$.

Denote by $c_k(G)$ the number of $k$-cycles in $G$, and by
$c_k(G,e)$ the number containing a specified edge $e$. Cycles are counted
as subgraphs. The \emph{cycle spectrum} of $G$~\cite{L21} and the
spectrum through $e$ are, respectively,
\[
 \mathrm{CS}(G)=\{k:c_k(G)>0\},\qquad
 \mathrm{CS}(G,e)=\{k:c_k(G,e)>0\}.
\]
All intervals of lengths are integer intervals.

Alahmadi, Aldred and Thomassen~\cite{AAT} proved that every
$5$-connected planar triangulation of order $n$ has $2^{\Omega(n)}$
Hamilton cycles. Lo and Zamfirescu~\cite{LZ} observed that the same
argument gives $2^{\Omega(n)}$ cycles of each length in $[n-7,n]$.

\medskip
\noindent\begingroup
\setlength{\fboxsep}{0pt}%
\colorbox{navy!5}{\color{navy}\vrule width 2.4pt\hspace{11pt}%
\begin{minipage}{\dimexpr\linewidth-24.4pt\relax}
\vspace{8pt}
\textbf{Question of Lo and Zamfirescu} \cite[end of Section~2]{LZ}\par
\smallskip\color{black}%
Let $G$ be a $5$-connected planar triangulation of order $n$.
Is there a set $S\subseteq \mathrm{CS}(G)$ with $|S|\to\infty$ as $n\to\infty$
such that $c_k(G)=2^{\Omega(n)}$ for every $k\in S$?
\par\vspace{9pt}
\end{minipage}\hspace{11pt}}%
\endgroup
\par\medskip
\noindent We prove that for every $5$-connected planar graph one may take
$S$ to be an interval of more than $n/600$ consecutive lengths
ending at $n$.

\begin{theorem}\label{five}
Let $G$ be a $5$-connected planar graph of order $n$ and let
$r=\ceil{n/400}$. Then
\[
 c_{n-i}(G)\ge\binom ri\left(\frac53\right)^{r-i}
 \qquad (0\le i\le r).
\]
\end{theorem}

A $4$-connected planar triangulation may have only quadratically
many Hamilton cycles. A \emph{double wheel} consists of a cycle
and two nonadjacent vertices joined to every vertex of the cycle.
Liu, Wang and Yu~\cite{LWY} proved the conjecture of Hakimi,
Schmeichel and Thomassen~\cite{HST} that a $4$-connected planar
triangulation of order $n$ has at least $2(n-2)(n-4)$ Hamilton
cycles, with equality precisely for double wheels. Lo and
Qian~\cite{LQ} obtained $2^{\Omega(n)}$ Hamilton cycles in
$4$-connected planar triangulations with $O(n)$ vertex cuts of size four.
Lo and Zamfirescu~\cite[Theorem~3]{LZ} showed that every $4$-connected
planar triangulation has $\Omega(n)$ cycles of each length in $[3,n]$.

The double wheel has minimum degree four. For $4$-connected planar
triangulations of minimum degree at least five, Liu and Yu~\cite{LY}
proved a lower bound of $2^{\Omega(n^{1/4})}$ on the number of
Hamilton cycles. The next two theorems give a lower bound of
$2^{\Omega(\sqrt n)}$ for an interval of lengths without any
restriction on the face degrees.

\begin{theorem}\label{four}
Let $G$ be a $4$-connected planar graph of order $n$ with $\delta(G)\ge5$.
Then
\[
 c_{n-i}(G)\ge\binom ri\left(\frac53\right)^{r-i}
 \qquad (0\le i\le r),\qquad r=\left\lceil\frac{\sqrt n}{15}\right\rceil.
\]
\end{theorem}

\begin{theorem}\label{edge}
Let $G$ be as in Theorem~\ref{four}. For every $e\in E(G)$,
\[
 c_{n-i}(G,e)\ge\binom ri\left(\frac53\right)^{r-i}
 \qquad (0\le i\le r),\qquad r=\left\lceil\frac{\sqrt n}{30}\right\rceil.
\]
\end{theorem}

For $0\le i\le\floor{2r/3}$, the lower bounds in
Theorems~\ref{five}--\ref{edge} are at least $(5/3)^r$.
Indeed, among $r$ elements take $\floor{i/2}$ disjoint triples
and, if $i$ is odd, a disjoint pair. This uses $\ceil{3i/2}\le r$
elements. Choosing two from each triple and one from the pair,
if present, gives $\binom ri\ge(5/3)^i$, since $3>(5/3)^2$
and $2>5/3$. Thus in Theorem~\ref{five} we may take
$S=[n-\floor{2r/3},n]$, with $|S|=1+\floor{2r/3}>n/600$.

Lo and Zamfirescu~\cite[Section~4]{LZ} also asked about the number of
cycles of a given length through a fixed edge. They observed that for length $n-1$ the
best general lower bound under $4$-connectivity has order $n$.
If $\delta(G)\ge5$, Theorem~\ref{edge} gives $c_{n-1}(G,e)\ge r(5/3)^{r-1}$ with $r=\ceil{\sqrt n/30}$.

\medskip
By Tutte's theorem~\cite{T}, every $4$-connected planar graph of order
$n$ is Hamiltonian. Bondy~\cite{B} conjectured that at most one length in
$[3,n]$ is missing from its cycle spectrum, and that this length
must be even. Malkevitch~\cite{M} conjectured that the presence of
a $4$-cycle implies pancyclicity, that is, $\mathrm{CS}(G)=[3,n]$.
The line graph of the dodecahedral graph shows that length four
can be missing~\cite{F}. Lo~\cite{L26} conjectured that
$\{3\}\cup[5,n-1]\subseteq \mathrm{CS}(G-v)$ for every vertex $v$, and
proved this for line graphs of cyclically $4$-edge-connected cubic
planar graphs.

Every graph in Theorem~\ref{four} contains a $4$-cycle. Indeed,
Euler's formula gives at least $2m-4n+8\ge n+8$ triangular
faces. As $m<3n$, two of these faces share an edge and their
union has a $4$-cycle as its boundary. Thus Malkevitch's conjecture
predicts that every such graph is pancyclic. Lo~\cite{L21} proved
that every Hamiltonian planar graph of minimum degree at least five
contains all lengths in $[\floor{n/4},\ceil{3n/4}+3]$.

For $4$-connected planar graphs in general, Chen, Fan and
Yu~\cite[Theorem~1.3]{CFY} and Cui, Hu and Wang~\cite{CHW},
together with the earlier results cited there, established
$[n-7,n]\subseteq \mathrm{CS}(G)$ for $n\ge10$.
Chen, Fan and Yu~\cite[Conjecture~1.2]{CFY} conjectured that
$[\max\{3,n-25\},n]\subseteq \mathrm{CS}(G)$. They went on to ask whether, for all sufficiently large $n$,
one can replace $25$ by a nonconstant function of $n$. For
$\delta(G)\ge5$ we can take $\lceil\sqrt n/15\rceil$.

\begin{theorem}\label{cfy}
Let $G$ be a $4$-connected planar graph of order $n$ with
$\delta(G)\ge5$. Then
\[
 \bigl[n-\max\{9,\lceil\sqrt n/15\rceil\},n\bigr]\subseteq \mathrm{CS}(G).
\]
Moreover, for every $e\in E(G)$,
\[
 [n-\lceil\sqrt n/30\rceil,n]\subseteq \mathrm{CS}(G,e).
\]
\end{theorem}

In particular, the interval $[n-25,n]$ occurs for $n>360^2$,
and all its lengths occur through any prescribed edge for $n>720^2$.
The constant $9$ in Theorem~\ref{cfy} comes from deleting two
vertices while preserving $4$-connectivity.

\medskip
Lo~\cite[Proposition~5]{L23} and Mohar and Shantanam~\cite{MS}
proved that $|\mathrm{CS}(G,e)|\ge\ceil{n/2}+1$ for every edge $e$ of
a $4$-connected planar graph. Mohar and Shantanam conjectured
the lower bound $\ceil{2(n-2)/3}$, as recorded by Lo and
Zamfirescu~\cite[Section~4]{LZ}. The proof of Lo's Proposition~5
in fact gives the following bound in terms of $m$.

\begin{theorem}\label{ms}
Let $G$ be as in Theorem~\ref{four}, with $m$ edges. For every $e\in E(G)$,
\[
 |\mathrm{CS}(G,e)|\ge\left\lceil\frac{m-n}{2}\right\rceil+1
            \ge\left\lceil\frac{3n}{4}\right\rceil+1.
\]
\end{theorem}

Since $3n/4>2(n-2)/3$, Theorem~\ref{ms} proves the conjecture
of Mohar and Shantanam when $\delta(G)\ge5$. For a triangulation
$m=3n-6$, so every length from $3$ to $n$ occurs through $e$.

\medskip
Throughout the proofs $G$ is a $4$-connected plane graph with
$\delta(G)\ge5$, so $5n\le2m\le6n-12$ and $n\ge12$.
A $k$-cut is a $k$-vertex cut. In a graph $H$, we denote the
degree of $x$ by $d_H(x)$, its neighbourhood by $N_H(x)$ and
the distance between $x$ and $y$ by $d_H(x,y)$. We write
$N_H[x]=N_H(x)\cup\{x\}$ and $N_H[X]=\bigcup_{x\in X}N_H[x]$,
omitting the subscript when $H=G$. Two vertices are \emph{cofacial}
if they lie on a common face. For $f\in F(G)$, let $\partial(f)$
denote its boundary and $d(f)$ its degree. Put $D=3n-6-m$ and
$b(x)=\sum_{f\ni x}(d(f)-3)$. At most $b(x)$ vertices outside
$N[x]$ are cofacial with $x$. By~Euler's~formula,
\[
 D=\sum_{f\in F(G)}(d(f)-3),\qquad
 |\{x\in V(G):d(x)=5\}|=12+2D+\sum_{d(x)\ge7}(d(x)-6).
\]

\medskip
In Section~\ref{methods} we obtain lower bounds on the number of
long cycles by counting Hamilton cycles after vertex deletions.
Section~\ref{aux} describes how the $4$-cuts of $G$ restrict
the choice of vertices to delete. We prove
Theorems~\ref{five}--\ref{ms} in Section~\ref{proofs}.
In Section~\ref{conclude} we use chords of a Hamilton cycle to
give a sufficient condition for $G$ to have exponentially many
cycles of each of linearly many distinct lengths.

\endgroup
\section{Counting cycles by deleting vertices}\label{methods}

\subsection{The counting argument}
Delete a stable set $Z$ from $G$, then restore any subset of $Z$,
each vertex with any four incident edges. Call $Z$ \emph{admissible}
if every resulting graph, including $G-Z$, is Hamiltonian. If $Z$
avoids both endpoints of an edge $e$ and the Hamilton cycle can always be
taken through $e$, call $Z$ \emph{admissible for $e$}.

Let $Z$ be admissible, with $|Z|=r$. Following Alahmadi, Aldred and
Thomassen~\cite[proof of Theorem~2]{AAT}, fix five incident edges at
each vertex of $Z$. For each choice of $i$ vertices to omit, we can
restore the others in $5^{r-i}$ ways by leaving out one of the five
edges at each. Each Hamilton cycle determines the omitted vertices
and occurs in at most $3^{r-i}$ choices, since neither cycle edge
at a restored vertex can be left out. Hence
\begin{equation}\label{count}
 c_{n-i}(G)\ge\binom ri(5/3)^{r-i}\qquad(0\le i\le r).
\end{equation}
The same argument applies to $c_{n-i}(G,e)$ if $Z$ is admissible
for $e$. In either case it suffices to find a set of size at least
$r$, as the bound increases with $r$ for fixed $i$.

If $G-Z$ is $4$-connected, so is every graph obtained by restoring
vertices of $Z$, since each restored vertex has four neighbours in $G-Z$.
Tutte's theorem~\cite{T} then gives admissibility. This condition
on $G-Z$ can force $|Z|\le16$ even for arbitrarily large $n$.

Draw arbitrarily many nested concentric squares, turning each by
$45^\circ$ from the previous one. Join each vertex to its two
nearest vertices on the next square. At either end identify
the end square with the quadrilateral face of an icosahedral
graph minus one edge. Two consecutive squares induce the square
of an $8$-cycle, which is $4$-connected since three deletions
cannot leave two gaps of two consecutive vertices. Both caps
are $4$-connected by the $5$-connectivity of the icosahedral
graph. Consecutive pieces share four vertices, so the graph
is $4$-connected and has minimum degree five.

Each square is a $4$-cut. If $Z$ is stable and $G-Z$ is $4$-connected,
putting back $Z\setminus\{z\}$ shows that $G-z$ is $4$-connected
for each $z\in Z$. Thus $Z$ misses all squares and $|Z|\le16$.

\subsection{Cuts after vertex deletion}
Let $R$ be the graph on $V(G)$ in which two distinct vertices
are adjacent if and only if they are cofacial in $G$. In a triangulation $R=G$.
In general $R$ is the simple \emph{latching graph} of Grigoriev
et al.~\cite[Definition~5 and Proposition~6]{GKTZ}.

\begin{lemma}[Grigoriev, Kobayashi, Tamaki and van der Zanden
{\cite[Proposition~9]{GKTZ}}]\label{minimal}
If $X$ is an inclusion-minimal separator of two specified vertices
of $G$, then $R[X]$ is a cycle.
\end{lemma}

To ensure that every cut of size at most three in $G-Z$ extends
to a $4$-cut of $G$ by adding one vertex of $Z$, we impose the
following condition.
\begin{quote}
\noindent $(*)$ \quad $Z$ is stable in $R$, and every induced cycle
of $R$ meeting $Z$ at least twice has at least four vertices outside $Z$.
\end{quote}
For a stable set, a violation can only be a $4$- or $5$-cycle with
two chosen vertices or a $6$-cycle with three. In particular,
pairwise distance at least three in $R$ suffices. Also, $(*)$
passes to subsets.

Recall that a $k$-cut in a $k$-connected plane graph, $k\ge3$,
leaves exactly two components. Each component has all $k$ cut
vertices as neighbours, so contracting three components would
give a $K_{3,3}$ minor.

\begin{lemma}\label{lifting}
Suppose $Z$ satisfies $(*)$. Every graph $H$ obtained by deleting
and restoring vertices as above is $3$-connected. Each $3$-cut $S$
of $H$ is disjoint from $Z$ and extends to a $4$-cut $S\cup\{x\}$
of $G$ with $x\in Z$. The two cuts separate the same pairs of
vertices outside $S\cup Z$.
\end{lemma}
\begin{proof}
Every such $H$ contains $G-Z$, which has at least five vertices
by stability and the degree condition. Let $S$ be a cut of $H$
of size at most three. Each restored vertex outside $S$ still has
a neighbour in $G-(S\cup Z)$. Thus we can choose two vertices of
$G-(S\cup Z)$ in different components of $H-S$.

In $G$ these vertices have a minimal separator $X\subseteq S\cup Z$.
By Lemma~\ref{minimal}, $R[X]$ is a cycle. It has at most three
vertices outside $Z$, hence at most one in $Z$ by $(*)$. As
$|X|\ge4$, we have $|S|=3$, $S\cap Z=\varnothing$ and
$X=S\cup\{x\}$ for some $x\in Z$.

This proves $3$-connectivity for every $H$, including $G-Z$.
Thus $G-(S\cup Z)$, $H-S$ and $G-X$ each have two components.
The first graph is a subgraph of the other two, and the chosen
vertices are separated in all three. Hence the three partitions
agree on $V(G)\setminus(S\cup Z)$.
\end{proof}

\subsection{A Hamilton cycle through an edge}
By Sanders' theorem~\cite{Sanders}, in the form stated by Schmid
and Schmidt~\cite[Theorem~2]{SS}, any two distinct vertices of a
$2$-connected plane graph can be joined by a path $P$ through a
prescribed outer edge so that each component off $P$ has at most
three neighbours on $P$. A component meeting the outer cycle has
at most two, since its bridge contains an outer edge.

\begin{lemma}\label{tutte}
Let $H$ be a $3$-connected plane graph, $f$ a face of $H$,
$e$ an edge of $\partial(f)$ and $v$ a vertex off $e$. Suppose that for every $3$-cut $S$ of
$H$, one component of $H-S$ contains $v$ and the other meets
$\partial(f)$. Then $H$ has a Hamilton cycle through $e$.
\end{lemma}
\begin{proof}
Take $f$ as the outer face. Choose a neighbour $u$ of $v$ off $e$
and close Sanders' $uv$-path through $e$ with $uv$. The resulting
cycle has at least four vertices since $uv$ and $e$ are disjoint.
By $3$-connectivity, any component off the cycle has exactly
three neighbours on it and misses the outer cycle. These neighbours
form a $3$-cut leaving a component that contains neither $v$ nor
an outer vertex, a contradiction.
\end{proof}

In particular, every edge of a $4$-connected plane graph lies on
a Hamilton cycle. In a $3$-connected plane graph whose $3$-cuts
all separate $a$ from $b$, take $v=b$, any edge $e$ at $a$ missing
$b$, and either face at $e$.

By Lemmas~\ref{lifting} and~\ref{tutte}, a set $Z$ satisfying
$(*)$ is admissible if all $4$-cuts meeting it separate the same
two vertices of $G-Z$. To prescribe an edge $e$ of $G-Z$, fix
a vertex of $G-Z$ off $e$ and a face $f$ of $G$ incident with $e$.
It suffices that each $4$-cut meeting $Z$ separate the fixed
vertex from some vertex of $\partial(f)$ outside $Z$. This boundary
vertex may depend on the cut. Indeed, after deletion and restoration,
the face containing $f$ still has $e$ and all surviving vertices of
$\partial(f)$ on its boundary. If no $4$-cut meets $Z$,
then $G-Z$ is $4$-connected and both criteria apply.

\subsection{Choosing the vertices}
For a $4$-connected planar triangulation in which any two vertices
have at most $q$ common neighbours, Liu and Yu~\cite[Lemma~2.5]{LY}
found a stable set of size at least $n/(108q)$ meeting each
$4$-cycle at most once. The next lemma allows nontriangular faces
and excludes a prescribed set $B$.

\begin{lemma}\label{pack}
Let $B\subseteq V(G)$. If any two vertices of $G$ have at most
four common neighbours outside $B$, there is a set
$Z\subseteq V(G)\setminus B$ satisfying $(*)$ with
$n\le400|Z|+9|B|$.
\end{lemma}

\begin{proof}
Choose $Z$ of maximum size subject to $(*)$ and $Z\cap B=\varnothing$.
We bound $|Z|$ twice, first using vertices incident only with triangles
and then using vertices of degree five. Both times we use the
Caro--Wei bound~\cite[Theorem~2.1]{Rau}. In a random ordering of
the vertices of a graph $H$, those preceding all their neighbours
form a stable set of expected size $\sum_{x\in V(H)}1/|N_H[x]|$.

\medskip\noindent
\emph{Vertices incident only with triangles.}
Let $U$ consist of the vertices of degree at least seven.
Form a graph $H$ on the vertices outside $B\cup U$ incident only
with triangles and having at most one neighbour in $U$. Join two
if they are at distance at most two in $G-U$ or lie on a common
induced $5$-cycle of $R$.

Every stable set in $H$ satisfies $(*)$. Indeed, its vertices have
the same neighbours in $R$ as in $G$. They are therefore nonadjacent
in $R$, and all common neighbours of any two lie in $U$. On a
forbidden $4$- or $6$-cycle they would alternate, giving each two
neighbours in $U$. The definition of $H$ excludes the $5$-cycle.

For each vertex outside $B\cup U$ with at least two neighbours in
$U$, join two of them by an edge through that vertex. This gives a
plane multigraph on $U$ of multiplicity at most four. Removing
each vertex of degree seven in $G$ costs at most seven edges.
By planarity the remaining multigraph has at most $4\cdot3=12$
times as many edges as vertices. Including $U$ itself, we have
excluded at most $8$ vertices per vertex of degree seven and
$13\le16$ per vertex of higher degree.

Fix $x\in V(H)$. Each $a\in N(x)\setminus U$ has at most three
neighbours outside $N[x]$, since it is adjacent to $x$ and to
the two vertices next to it around $x$. Thus at most
$1+6(1+3)=25$ vertices lie within distance two of $x$ in $G-U$.

Any further neighbour $y$ of $x$ in $H$ lies on an induced
$5$-cycle $xacyzx$ in $R$. Only $ac$ can be missing in $G$.
Since $xzy$ is not a path in $G-U$, $z$ is the unique neighbour
of $x$ in $U$. As $az\notin E(R)$, we can exclude $z$ and the two
vertices next to it around $x$ when choosing $a$. This leaves at
most three choices. For each $a$ there are at most $3+b(a)$ choices
for $c$, since $c\notin N[x]$. For each $c$ there are at most
four common neighbours $y$ of $c,z$ outside $B$.

Since $25+3\cdot3\cdot4\le64$, we have $|N_H[x]|\le64+4\sum_a b(a)$,
where we may sum over all $a\in N(x)\setminus U$. Thus
\[
 1-\frac{64}{|N_H[x]|}\le
 \frac{\sum_a b(a)}{16+\sum_a b(a)}
 \le\sum_a\sum_{f\ni a}\frac{d(f)-3}{d(f)+13}.
\]
For the last inequality, expand each $b(a)$ by faces. In the
denominator of each term keep only $16$ and the contribution
$d(f)-3$ of that face.

Sum over $x\in V(H)$. By Caro--Wei the left side sums to at least
$v(H)-64|Z|$. A face of degree $j\ge4$ occurs at most $4j$ times
on the right, since each $a\notin U$ on its boundary has degree
at most six and its two boundary neighbours are outside $V(H)$.
Including the $j$ boundary vertices excluded from $H$, this face
accounts for at most
\[
 j+4j\,\frac{j-3}{j+13}\le5(j-3)\qquad(j\ge4).
\]
Together with the exclusions already counted, this gives
\[
 n\le64|Z|+|B|+5D+8\sum_{y\in U}\min\{d(y)-6,2\}.
\]

\medskip\noindent
\emph{Vertices of degree five.}
Start with the set $S$ of vertices of degree five outside $B$.
Consider the faces in any order. On each face select three vertices,
giving priority to those currently outside $S$. If just one lies
outside $S$, select it and its two boundary neighbours. Delete
from $S$ all unselected vertices on the face. We lose at most
$d(f)-3$ vertices on each face $f$, hence at most $D$ in all.

If $d(y)\ge6$, then $y$ was never in $S$. A face at $y$ can
retain two vertices of $S$ only if they are the two boundary
neighbours of $y$. Traverse each face boundary with the face on
the left and omit the predecessor of $y$ from the count. This
leaves at most one vertex of $S$ per face and misses none of
$N_R(y)\cap S$, since each omitted neighbour follows $y$ on
the other face at their edge. Thus $|N_R(y)\cap S|\le d(y)$.

For each $y\in U$ discard at most $\max\{d(y)-8,0\}$ more vertices
so that $|N_R(y)\cap S|\le8$. By the degree count in Section~1,
\[
 |S|\ge12+D-|B|+\sum_{y\in U}\min\{d(y)-6,2\}.
\]
Eliminating the common sum gives $n+96\le64|Z|+9|B|+8|S|-3D$.

On the final set $S$ join vertices at distance at most two in $R$.
Every stable set in this graph satisfies $(*)$. To count the closed
neighbourhood of $x\in S$, count $x$ and, for each $y\in N_R(x)$,
count $y$ if it belongs to $S$ and the vertices of $S$ in
$N_R(y)\setminus N_R[x]$. If $d(y)\ge6$, we count at most seven
via $y$, since $y\notin S$ and $x$ is already one of the at most
eight vertices of $N_R(y)\cap S$.

If $d(y)=5$, only faces at $y$ missing $x$ can contribute vertices
outside $N_R[x]$. Each contains at most two vertices of
$S\setminus\{y\}$, with one possible exception. A face retaining
three such vertices must have selected all three from $S$. By
priority its whole boundary was then in $S$, so this face deleted $y$.
This happens at most once, and we count the third vertex in place
of $y$. At most three faces at $y$ miss $x$ if $xy\in E(G)$, and
at most four otherwise. The bounds are thus $1+2\cdot3=7$ and
$1+2\cdot4=9$, respectively.

The closed neighbourhood has size at most $1+5\cdot7+9b(x)=36+9b(x)$.
Since each face retains at most three vertices of $S$, we have
$\sum_{x\in S}b(x)\le3D$. By Caro--Wei,
\[
 324|Z|\ge\sum_{x\in S}\frac{324}{36+9b(x)}
 \ge\sum_{x\in S}(8-b(x))\ge8|S|-3D,
\]
where the middle inequality follows from $(b(x)-2)^2\ge0$.
Hence $n+96\le388|Z|+9|B|$, as required.
\end{proof}

\section{Four-vertex cuts}\label{aux}

Suppose for the next two subsections that $G$ has a $4$-cut.
The vertex set of either component left by a $4$-cut is a
\emph{side}. An inclusion-minimal side is an \emph{end}.
Every side contains an end, so the number $t$ of ends is at
least two. We shall see that one vertex can be deleted from each
end simultaneously while preserving $4$-connectivity.

\newpage
\subsection{Intersections of sides}
The cut corresponding to a side $X$ is $N[X]\setminus X$.
We write $X'=V(G)\setminus N[X]$ for the opposite side, and call
$X$ a \emph{side at $x$} if $x$ belongs to the cut. A minimal
side at $x$ is inclusion-minimal among all sides at $x$.

In Mader's terminology~\cite{Mad} the sides are fragments.
Let $X,Y$ be intersecting sides with at least four vertices outside
$X\cup Y$. This last condition holds whenever $X'\cap Y'\ne\varnothing$,
for then $N[X\cup Y]\setminus(X\cup Y)$ separates $X\cup Y$ from
$X'\cap Y'$ and so has at least four vertices. We have
\begin{equation}\label{intersect}
 |N[X\cap Y]|+|N[X\cup Y]|\le |N[X]|+|N[Y]|=|X|+|Y|+8.
\end{equation}
Indeed, $N[X\cup Y]=N[X]\cup N[Y]$ and
$N[X\cap Y]\subseteq N[X]\cap N[Y]$. By $4$-connectivity, the
two terms on the left are at least $|X\cap Y|+4$ and $|X\cup Y|+4$,
respectively. These bounds sum to $|X|+|Y|+8$, so equality holds
throughout and $N[X\cap Y]=N[X]\cap N[Y]$.

The four vertices of $N[X\cap Y]\setminus(X\cap Y)$ separate
$X\cap Y$ from $X'$. Since a $4$-cut leaves just two components,
$X\cap Y$ is a side. It is a side at $x$ whenever $X$ is a side
at $x$ and $x\in N[Y]$. Likewise, if $X'\cap Y'\ne\varnothing$,
then $X\cup Y$ is a side.

For any $X\subseteq V(G)$ with $G-X$ connected, $G-X$ lies in one
face of $G[X]$. Only vertices on its boundary can be cofacial
with a vertex outside $X$. Thus if $G[X]$ is not outerplanar,
some $v\in X$ satisfies $N_R[v]\subseteq X$.

\begin{lemma}\label{ends}
Every side $X$ has at least five vertices and contains a vertex
$v$ with $N_R[v]\subseteq X$. Each end lies in one side of every
$4$-cut, and distinct ends are disjoint. Likewise, a minimal
side at $x$ lies in one side of every $4$-cut through $x$.
\end{lemma}
\begin{proof}
Contract $X'$ to a vertex joined once to each vertex of the cut.
Delete the edges within the cut. Join the four cut vertices in
cyclic order by drawing a cycle close to the resulting star.
Of the at most $3(|X|+5)-6$ edges, eight miss $X$. Thus at most
$3|X|+1$ edges of $G$ meet $X$. The degree sum in $X$ is at
least $5|X|$ and counts the internal edges twice, so
$e(G[X])\ge2|X|-1$. By simplicity $|X|\ge5$. Also $G[X]$
is not outerplanar, since an outerplanar graph of this order has
at most $2|X|-3$ edges. As $G-X$ is connected, the observation applies.

Let $X$ be an end, or a minimal side at $x$. Take any $4$-cut
with sides $Y,Y'$, requiring the cut to contain $x$ in the
second case. Since every side has more than four vertices,
each of $X,X'$ meets at least one of $Y,Y'$ and conversely.
We may therefore label the sides so that both $X\cap Y$ and
$X'\cap Y'$ are nonempty. By~\eqref{intersect}, $X\cap Y$ is
a side, and in the second case it is a side at $x$. Minimality
gives $X\subseteq Y$. In particular, two ends that meet must
coincide, by applying this conclusion to their defining cuts.
\end{proof}

Choose one vertex $v$ with $N_R[v]\subseteq X$ in each end $X$.
These closed neighbourhoods are disjoint, so the chosen set
satisfies $(*)$. It misses every $4$-cut. By Lemma~\ref{lifting}
deleting it preserves $4$-connectivity. The same holds for any subset.

\subsection{Cuts through a common vertex}
We show that, with $O(t)$ exceptions, each vertex on a $4$-cut
determines how the cut partitions the ends. The set $T$ will
allow us to prescribe an edge in Theorem~\ref{edge}.

\begin{samepage}
\begin{lemma}\label{cutsplit}
Let $T\subseteq V(G)$ be empty or have at least four vertices.
There is a set $B$ of at most $16(2t-3)$ vertices, at most
$8(2t-3)$ if $T=\varnothing$, with the following properties.
\begin{itemize}
\item[(i)] For each $x\notin B$ on a $4$-cut, all $4$-cuts through
$x$ induce the same partition of the ends. If $T\ne\varnothing$,
they also separate a fixed vertex of $T$ from a fixed end,
both of which may depend on $x$.
\item[(ii)] Any two vertices have at most four common neighbours
outside $B$.
\end{itemize}
\end{lemma}
\end{samepage}
\begin{proof}
Consider the partitions of the ends arising from minimal sides
at vertices. Any two have disjoint parts, one from each.
Indeed, let $X$ be a minimal side at $x$ and let $Y,Y'$ be the
sides of the other cut. If all four intersections of $X,X'$ with $Y,Y'$ contain
ends, label the sides so that $x\in N[Y]$. By~\eqref{intersect},
$X\cap Y$ is a side at $x$ properly contained in $X$, contrary to
minimality.

Fix an end and take the part avoiding it from each such partition.
These parts are pairwise nested or disjoint. Adjoin all singletons
and the full set of the other $t-1$ ends. The inclusion tree has
$t-1$ leaves and at least two children at every internal vertex.
Thus there are at most $2t-3$ such partitions.

For each part of each partition take the largest side containing
precisely those ends. Such a side exists since any two
candidates share an end and their opposites share another, so
their union is again a candidate by~\eqref{intersect}. When possible,
also take the largest such side missing $T$.
Let $B$ be the union of the corresponding cuts, at most four
per partition, or two if $T=\varnothing$.

Fix $x\notin B$ on a $4$-cut. Take minimal sides $X,Y$ at $x$,
one on each side of the cut. Enlarge them to the chosen sides
with the same ends, using those disjoint from $T$ if both $X$
and $Y$ miss $T$. Each enlargement contains a neighbour of $x$
and hence $x$ itself, since $x\notin B$. Their intersection
contains no end and so is not a side. By~\eqref{intersect} at
most three vertices lie outside their union. An end missed by
$X,Y$ would lie entirely among these vertices by Lemma~\ref{ends},
which is impossible. Nor can both miss $T$ if $|T|\ge4$, since
then their enlargements would also miss $T$.

By Lemma~\ref{ends}, $X$ and $Y$ each lie on one side of every
$4$-cut through $x$. They must lie on opposite sides, since each
side contains an end. If $T\ne\varnothing$, we may suppose $X$
meets $T$. All these cuts then separate any vertex of $X\cap T$
from any end in $Y$, proving (i).

For (ii), suppose two vertices have five common neighbours
outside $B$. Number the five two-edge paths cyclically with
an extra vertex between paths $1,2$, possible since $n>7$.
Paths $1,2,4$ bound three regions, each containing a vertex
(the extra vertex and the internal vertices of paths $3,5$).
Each boundary is a $4$-cut. Since its deletion leaves just two
components, each open region gives a side. Choose an end between
paths $1,2$ and another between $2,4$. The cut formed by paths
$2,4$ separates these ends, whereas that formed by $1,4$ does not.
This contradicts (i) at the internal vertex of path $4$.
\end{proof}

\subsection{Deleting two vertices}
For the interval $[n-9,n]$ in Theorem~\ref{cfy} we shall delete
two vertices while preserving $4$-connectivity.

\begin{lemma}\label{pair}
There are vertices $x,y$ with $d_R(x,y)\ge3$ such that
neither lies in a $4$-cut of $G$. In particular,
$G-\{x,y\}$ is $4$-connected and $\{x,y\}$ is admissible.
\end{lemma}
\begin{proof}
If $G$ has a $4$-cut, take one vertex from each of two ends
as after Lemma~\ref{ends}. Suppose $G$ is $5$-connected and choose
a vertex $x$ of degree five minimizing $b(x)$. Averaging over
the at least $12+2D$ vertices of degree five gives
\[
 b(x)\le\frac{\sum_{f\in F(G)}d(f)(d(f)-3)}{12+2D}
 \le\frac{D(D+3)}{12+2D}\le D/2,
\]
since $d(f)\le D+3$ for every face $f$.

Put $J=G-N_R[x]$. As $d_R(x)\le5+D/2$ and $D\le n/2-6$,
we have $v(J)=n-1-d_R(x)\ge3n/4-3\ge6$.
Deleting $x$ exposes a face bounded by a cycle on $N_R(x)$,
since $G-x$ is $4$-connected. The edges of this cycle and the
five edges at $x$ miss $J$. Summing degrees in $G$ over $V(J)$
therefore gives
\[
 e(J)\ge5v(J)-m+5+d_R(x)=2v(J)+8+D-2d_R(x)\ge2v(J)-2.
\]
Thus $J$ is not outerplanar. Since $G[N_R[x]]$ is connected,
the observation before Lemma~\ref{ends} gives $y$ with
$N_R[y]\subseteq V(J)$, so $d_R(x,y)\ge3$. Apply Lemma~\ref{lifting}.
\end{proof}

\newpage
\section{Proofs of the main theorems}\label{proofs}
\subsection{The counting bounds}
By~\eqref{count} it suffices to find large admissible sets.

\begin{mainproof}{five}
No two vertices have three common neighbours. Indeed, some
face of the resulting $K_{2,3}$ would contain a further vertex,
since $n\ge12$. Its boundary would separate that vertex from
the fifth vertex of the $K_{2,3}$, contrary to $5$-connectivity.
Lemma~\ref{pack} with $B=\varnothing$ gives a set of size at least
$n/400$ satisfying $(*)$. Since there are no $4$-cuts, deleting
this set preserves $4$-connectivity.
\end{mainproof}

\begin{mainproof}{four}
Let $p$ be the maximum size of an admissible set. It suffices to show
$n\le225p^2$. If $G$ is $5$-connected, the preceding proof
gives $n\le400p$ and Lemma~\ref{pair} gives $p\ge2$, so
$n\le200p^2$.

Suppose $G$ has a $4$-cut. The choice of one vertex per end
following Lemma~\ref{ends} gives $p\ge t$. Take $B$ from
Lemma~\ref{cutsplit} with $T=\varnothing$. By Lemma~\ref{pack} there is a set $Z$ outside
$B$ satisfying $(*)$ with $n\le400|Z|+72(2t-3)$.

For each pair of ends, count the vertices $x\in Z$ for which
every $4$-cut through $x$ separates the pair. The vertices counted
form an admissible set by the criterion following Lemma~\ref{tutte},
since each end contains an edge and hence a vertex outside $Z$.
Thus we count at most $p$ vertices per pair.

Each $x\in Z$ on a $4$-cut is counted at least $t-1$ times.
Indeed, by Lemma~\ref{cutsplit}(i) the cuts through $x$ induce
a single bipartition, and the pairs it separates form a connected
bipartite graph on the $t$ ends. A vertex on no $4$-cut is counted
for every pair. Thus $(t-1)|Z|\le\binom{t}{2}p$, or $2|Z|\le tp$.
Using $3(2t-3)\le t^2$, we obtain
\begin{equation}\label{refined}
 t\le p,\qquad n\le200tp+72(2t-3)\le224tp.
\end{equation}
In particular $n\le224p^2$, as required.
\end{mainproof}

\begin{mainproof}{edge}
Let $p_e$ be the maximum size of a set admissible for $e$.
If $G$ is $5$-connected, any singleton off $e$ is admissible for $e$.
Omitting the endpoints of $e$ from the set in the proof of
Theorem~\ref{five} costs at most one vertex by stability and gives
a set admissible for $e$. Thus $n\le400(p_e+1)\le800p_e^2$.

Suppose $G$ has a $4$-cut. No edge joins distinct ends, since
the cut of an end misses every end. Choosing one vertex from each
end disjoint from $e$ as after Lemma~\ref{ends} gives $p_e\ge t$
if $e$ misses all ends and $p_e\ge t-1$ otherwise.

Let $T$ consist of the endpoints of $e$ and one further vertex
from each of its two incident faces. These four vertices are
distinct by~\cite[proof of Proposition~6]{GKTZ}. Take $B$ from
Lemma~\ref{cutsplit}. By Lemma~\ref{pack} there is a set $Z$
outside $B\cup T$ satisfying $(*)$ with
\[
 n\le400|Z|+9\big(16(2t-3)+4\big)\le400|Z|+100t^2,
\]
since $3(2t-3)\le t^2$ and $t\ge2$.

Group the vertices $x\in Z$ by assigning to each an end $A$
disjoint from $e$ and a face $f$ at $e$ so that every $4$-cut
through $x$ separates $A$ from some vertex of $T$ on $\partial(f)$.
Each group is admissible for $e$ by the criterion following
Lemma~\ref{tutte}. Indeed, $A$ contains an edge and hence a vertex
outside $Z$, and $Z$ misses $T$. Thus each group has size at most $p_e$.

If $e$ misses all ends, Lemma~\ref{cutsplit}(i) supplies such a
pair $(A,f)$ for each $x$, with any choice allowed when $x$ lies
on no $4$-cut. There are at most $2t\le2p_e$ groups, giving
$n\le800p_e^2+100t^2\le900p_e^2$.

If $e$ meets an end, fix an endpoint in it and one face at $e$
for all $x$. Take $A$ opposite this end in the common partition
at $x$, or any other end if $x$ lies on no $4$-cut. There are
at most $t-1\le p_e$ groups and $t\le2p_e$, giving
$n\le400p_e^2+100t^2\le800p_e^2$.
\end{mainproof}

\subsection{Consecutive lengths and distinct lengths}

\begin{mainproof}{cfy}
By Theorems~\ref{four} and~\ref{edge}, it remains to show that
$[n-9,n]\subseteq\mathrm{CS}(G)$. Delete the two vertices given by
Lemma~\ref{pair}. The remaining graph is $4$-connected of order
$n-2\ge10$, so the results of Chen, Fan and Yu~\cite{CFY} and
Cui, Hu and Wang~\cite[Corollary~4.1]{CHW} give all lengths from $n-9$ to $n-2$.
Admissibility of the pair gives lengths $n-1$ and $n$ by~\eqref{count}.
\end{mainproof}

More generally, deleting an admissible set of size $r$ while
preserving $4$-connectivity gives $[n-r-7,n]\subseteq \mathrm{CS}(G)$
whenever $n-r\ge10$. If $G$ has a $4$-cut we may take
$r=t\le n/5$ by Lemma~\ref{ends}. If $G$ is $5$-connected
we may take $r=\ceil{n/400}$ by the proof of Theorem~\ref{five}.

\begin{mainproof}{ms}
Following Lo~\cite[proof of Proposition~5]{L23}, take a Hamilton
cycle through $e$ by Lemma~\ref{tutte}. Mark all chords on a side
containing at least half of the $m-n$ chords.

Of the arcs cut off by marked chords and avoiding $e$, replace
a shortest one by its chord. No other marked chord can have an end
inside this arc, as it would cross the chosen chord or cut off a
shorter arc. The chosen chord is the only new cycle edge, so
all other marked chords remain chords on the same side of the
shorter cycle. Repeat until none remain.
Each marked chord gives one new length through $e$ in addition
to $n$. The second inequality follows from $2m\ge5n$.
\end{mainproof}

\section{Exponentially many cycles of linearly many lengths}\label{conclude}

Suppose $G$ has a $4$-cut. By~\eqref{refined}, the largest
admissible set has size at least $\max\{t,n/(224t)\}$. Thus if
$t$ is bounded or $t=\Omega(n)$,~\eqref{count} and the estimate
following Theorem~\ref{edge} give exponentially many cycles of
each of $\Omega(n)$ consecutive lengths ending at $n$.
If we drop the requirement that the lengths be consecutive,
we can obtain a similar conclusion from the degrees of the vertices
and faces alone.

\begin{proposition}\label{switch}
For every $\epsilon>0$ there exist $c>0$ and $n_0$ such that every
$4$-connected planar graph $G$ of order $n\ge n_0$ with $\delta(G)\ge5$
and $D+h+\Delta(G)\ge\epsilon n$ satisfies $c_k(G)\ge2^{cn}$
for at least $cn$ distinct integers $k$. Here $D=3n-6-m$ and $h$ is
the number of vertices of degree at least six.
\end{proposition}

In particular, the proposition applies when the maximum degree is
bounded, since
\[
 n-12=2D+\sum_{v\in V(G)}(d(v)-5)\le2D+(\Delta(G)-5)h.
\]

\subsection{Shortening a cycle}
At each step the choice of chords may depend on the current cycle.

\begin{lemma}\label{many}
Suppose any subsequence of a list of $2s$ steps, where
$s=\Omega(n)$, can be performed on a given cycle in $G$.
Suppose each step shortens the current cycle and the resulting
cycle determines which steps were performed. Then $G$ has
$2^{\Omega(n)}$ cycles of each of $\Omega(n)$ distinct lengths.
\end{lemma}
\begin{proof}
Choose any subsequence of the first $s$ steps. Perform it, then
perform the last $s$ steps in order, recording the cycle after each
of these last steps. This gives $2^s$ disjoint lists of $s$ cycles,
since each recorded cycle determines the steps used. The lengths
in each list are distinct. Call a length rare if it occurs in
fewer than $2^s/n$ lists. Since there are fewer than $n$ lengths,
some list contains no rare length. Its $s$ lengths suffice.
\end{proof}

Orient a Hamilton cycle $C$ of $G$. We call a subpath of $C$
with its inherited orientation an \emph{interval}. Chords on the
same side joining two disjoint intervals have their ends in
opposite orders on the two intervals, provided the ends are distinct.

\newpage
\begin{lemma}\label{group}
Suppose we have $\Omega(n)$ triples $(P,Q,S)$ of intervals of $C$.
The intervals are pairwise disjoint except that within a triple
we allow $Q=S$. Each interval is an induced path in $G$.
In each $P$ mark three vertices, no two consecutive on $C$.
For each triple, choose on one side of $C$ a chord from each
mark to $Q$ and on the other side a chord from each mark to $S$.
Suppose the six ends in $Q\cup S$ are distinct.
Then $G$ has $2^{\Omega(n)}$ cycles of each of $\Omega(n)$
distinct lengths.
\end{lemma}
\begin{proof}
Keep at least half the triples, all with $Q=S$ or all with $Q\ne S$.
Each triple gives a step in Lemma~\ref{many}. It deletes edges
only within its own intervals, so the inserted chords persist
and identify the triples used.

\smallskip\noindent\emph{Three distinct intervals.}
Process the triples in any order, preserving the directions of unused
intervals. Their cyclic order may change, so at each step interchange
$Q,S$ if necessary to have $P,Q,S$ in this order on the current cycle.
Use the chords from the first two marks to $Q$ and the last two to
$S$. Their ends still occur in reverse order on each of $Q,S$.

Delete the edges between the outer marks along $P$ and between
the chosen ends along each of $Q,S$. The four chords join the
three remaining arcs and the middle mark into one cycle
(Figure~\ref{fig:moves}, left). From the first mark go to $Q$,
follow the cycle to $S$ and return to the last mark. Continue to
$Q$, pass through the middle mark to $S$ and follow the cycle back
to the start. All arcs keep their directions, and four chords
replace at least $4+1+1$ edges.

\begin{figure}[!ht]
\centering
\begin{minipage}[c]{.45\linewidth}\centering
\begin{tikzpicture}[font=\normalsize,>=stealth,line cap=round,semithick]
 \foreach \v/\a in {1/141,2/90,3/39,4/-13,5/-64,6/-116,7/-167}
  \coordinate (x\v) at (\a:1.65);
 \draw[black!55,densely dashed] (x1) arc(141:39:1.65) (x4) arc(-13:-64:1.65) (x6) arc(-116:-167:1.65);
 \foreach \v/\a/\b in {3/39/-13,5/-64/-116,7/-167/-219}{
  \draw (x\v) arc(\a:\b:1.65);
  \draw[->] (x\v) arc(\a:{.43*\a+.57*\b}:1.65);
 }
 \foreach \u/\v in {1/5,6/3,4/2,2/7}{
  \draw[navy,thick,preaction={draw=white,line width=3pt}] (x\u)--(x\v);
  \draw[navy,thick,->] (x\u)-- ($(x\u)!.74!(x\v)$);
 }
 \foreach \v in {1,...,7} \fill (x\v) circle(1.6pt);
 \node at (90:2.04) {$P$};
 \node at (-38.5:2.04) {$Q$};
 \node at (-141.5:2.04) {$S$};
\end{tikzpicture}
\end{minipage}
\begin{minipage}[c]{.45\linewidth}\centering
\begin{tikzpicture}[font=\normalsize,>=stealth,line cap=round,semithick]
 \foreach \v/\a in {1/135,2/45,3/-45,4/-135}
  \coordinate (y\v) at (\a:1.65);
 \draw[black!55,densely dashed] (y1) arc(135:45:1.65) (y3) arc(-45:-135:1.65);
 \draw (y4) arc(-135:-225:1.65);
 \draw[->] (y4) arc(-135:-185:1.65);
 \draw[rust,thick] (y3) arc(-45:45:1.65);
 \draw[rust,thick,->] (y3) arc(-45:5:1.65);
 \foreach \u/\v in {1/3,2/4}{
  \draw[navy,thick,preaction={draw=white,line width=3pt}] (y\u)--(y\v);
  \draw[navy,thick,->] (y\u)-- ($(y\u)!.74!(y\v)$);
 }
 \foreach \v in {1,...,4} \fill (y\v) circle(1.6pt);
 \node at (90:2.04) {$P$};
 \node at (-90:2.04) {$Q=S$};
\end{tikzpicture}
\end{minipage}
\caption{Cyclic order of the ends. Blue chords replace dashed arcs. Only the orange arc reverses.}
\label{fig:moves}
\end{figure}

\noindent\emph{Two distinct intervals.}
Let $Q=S$. Among all chords joining $P$ to $Q$ we seek two
with alternating ends, nonconsecutive on at least one interval.

Suppose no such pair exists. On each side of $C$ the chosen chords
at the outer marks delimit a subpath of $Q$, including both ends.
Every chord at the middle mark $x$ ends on both subpaths. Indeed,
on its own side it cannot cross either bounding chord or end in
$P$, which is induced. Missing the other subpath would give
alternation with a chord at a mark nonconsecutive with $x$.

Since $d(x)\ge5$, take three chord neighbours of $x$ in order on
$Q$. The middle one $y$ is interior to both subpaths. As $Q$ is
induced, the same bounding chords force every chord at $y$ to
end in $P$.

Each chord at $y$ other than $xy$ alternates with a chord at $x$.
If its end precedes $x$ on $P$, take a chord from $x$ ending
after $y$ on $Q$, and vice versa. By assumption both pairs of
ends are consecutive. As $d(y)\ge5$, there are at least two
such chords at $y$. Thus $x,y$ have two common neighbours in $P$
and at least one in $Q$. But every triangle is facial by
$4$-connectivity, and $xy$ borders only two faces.

Fix such an alternating pair for each triple. One chord per triple
on a fixed side of $C$ shows that the interval pairs do not interlace.
Order them by repeatedly removing a pair with the fewest intervals
in between. There are none, since any intervening interval would
have its partner there too.

Process the pairs in this order. Replace the subpaths between
the chosen ends by the two chords, removing at least three edges.
Alternation joins the two arcs into one cycle. Reverse an arc
free of later intervals (Figure~\ref{fig:moves}, right).
Thus later intervals keep their order and direction even if
steps are skipped.
\end{proof}

\subsection{Chords with both ends of bounded degree}

\begin{lemma}\label{chordcount}
Fix $M\ge6$ and $\gamma>0$. If at least $(1+\gamma)n$ chords
of a Hamilton cycle $C$ have both ends of degree at most $M$ in
$G$, then $G$ has $2^{\Omega(n)}$ cycles of each of $\Omega(n)$
distinct lengths. The implicit constants depend only on $M$ and
$\gamma$.
\end{lemma}
\begin{proof}
On each side of $C$ list the distinct ends of the chords in the
hypothesis in cyclic order. Mark the vertices common to the two
lists. The lists together have at most $n$ entries plus one per
mark. On each side the chords joining nonconsecutive entries are
noncrossing diagonals, so their number is at most the list size.

If there are fewer than $\gamma n/2$ marks, at least $\gamma n/4$
chords on one side join consecutive entries. Each cuts off an arc
with no entry in its interior. These arcs have disjoint interiors,
so we can replace any of them by their chords independently.
The inserted chords identify the choices. Apply Lemma~\ref{many}.

Otherwise, at each mark choose one such chord on each side.
The mark
and its two chosen neighbours form a set of three vertices.
Each vertex belongs to at most $M+1$ such sets, so a choice rules
out at most $3(M+1)$ intersecting sets and two adjacent marks.
Thus we can keep $\Omega(n)$ disjoint sets with pairwise
nonconsecutive marks.

Let $r$ be the number of chosen sets divided by $30$, rounded
down. Partition $C$ into $r$ intervals whose orders differ by at
most one. Since $r=\Omega(n)$, we may assume $r\ge3$, and each
interval meets only boundedly many chosen sets. Set aside every
interval that is not an induced path and discard every mark whose
set meets such an interval.

Group the remaining marks by the triple $(P,Q,S)$ of intervals
containing the mark and its two chosen neighbours, taking the
chord to $Q$ on a fixed side of $C$. Since $P$ is induced,
neither $Q$ nor $S$ equals $P$.

There are at most $12r$ groups. As the marks run along $P$,
the chosen ends on either side run in reverse order along
$C-V(P)$. Each target interval therefore occurs in one run.
Contracting the intervals and keeping one chord per joined pair
on a given side yields a simple plane graph with at most $3r$
edges. Each edge accounts for at most two runs, one from each end.
The first mark of each group begins a run on at least one side,
giving the bound.

Whenever a group has at least three marks, choose three and
discard all marks whose sets meet any of its intervals. At most
$24r$ marks remain, two per group. Since we started with at least
$30r$, we have discarded at least $6r$ in all. Each interval set
aside or triple chosen accounts for at most $3\lceil n/r\rceil$
marks by disjointness. Thus either we set aside $\Omega(n)$
intervals or we chose $\Omega(n)$ triples.

In the first case each interval set aside contains both ends of
a chord. Replacing the intervening subpaths by these chords gives
independent steps for Lemma~\ref{many}. In the second case the
triples have disjoint intervals. The three disjoint sets in each
triple give six distinct ends in $Q\cup S$, so Lemma~\ref{group}
applies.
\end{proof}

\subsection{The role of high degrees}
\begin{proof}[Proof of Proposition~\ref{switch}]
Suppose first that $D+h\ge\Delta(G)/8$.
Then $D+h\ge\epsilon n/9$. Fix $M\ge6$ so large that
$24/M\le\epsilon/18$, and let $A=\{v\in V(G):d(v)>M\}$.
Take a Hamilton cycle of $G$. Each vertex $v\in A$ is incident
with $d(v)-2$ chords. Hence the number of chords avoiding $A$
is at least
\begin{align*}
 m-n-\sum_{v\in A}(d(v)-2)
 &=n+D+6+\sum_{v\notin A}(d(v)-5)-3|A|\\
 &\ge n+D+h-4|A|
 \ge (1+\epsilon/18)n,
\end{align*}
where we used $m=3n-6-D$ and $|A|\le6n/M$.
Lemma~\ref{chordcount} gives the assertion.

\newpage
Now suppose $D+h<\Delta(G)/8$. Take a vertex $v$ of maximum
degree. Then $d(v)>8\epsilon n/9$.

Deleting $v$ exposes a face bounded by a cycle $C$ through all
its neighbours. This cycle is chordless since $G-v$ is
$3$-connected~\cite[Proposition~6]{GKTZ}. At most $4D$ vertices
lie on nontriangular faces of $G$, as $j\le4(j-3)$ for $j\ge4$.
With at most $h+4D$ exceptions, every neighbour $x$ of $v$ thus
has degree five and is incident only with triangles.

Write the neighbours of such an $x$ in cyclic order as $v,a,y,z,b$,
so $a,x,b$ are consecutive on $C$. By chordlessness $y,z$ lie
off $C$. The triangles at $x$ allow us to replace $ax$ by $ayx$
or $xb$ by $xzb$. If both $y$ and $z$ have degree at least six,
then $yz$ belongs to the subgraph induced by the $h$ vertices
of degree at least six. This subgraph has at most $3h$ edges.
Each bounds at most two faces of $G$, and the face $xyz$ determines
$x$ as its only vertex of degree five. Thus for at least
\[
 d(v)-(h+4D)-6h>d(v)/8
\]
choices of $x$ we can insert a vertex of degree five.

Choose one such insertion for each of these $x$. Each new vertex
is used at most five times and each edge of $C$ at most twice.
Thus each choice rules out at most six insertions including itself.
Perform more than $d(v)/48>\epsilon n/54$ insertions with distinct
edges and distinct new vertices. Undoing any subset shortens the
cycle by one at each step, and the restored edges identify the
subset. Lemma~\ref{many} applies.
\end{proof}

\subsection{The remaining case}
Consider a sequence of graphs as in Theorem~\ref{four} with
$n\to\infty$. Suppose that for each fixed $c>0$, all sufficiently
large graphs in the sequence have fewer than $cn$ lengths $k$
with $c_k(G)\ge2^{cn}$. Proposition~\ref{switch}
and Euler's formula give
\[
 D+h+\Delta(G)=o(n),\qquad
 \sum_{d(v)\ge6}(d(v)-5)=n-12-2D=n-o(n).
\]
Thus all but $o(n)$ vertices have degree five, although the
total excess over degree five is asymptotic to $n$.

By Theorem~\ref{five} all sufficiently large graphs in the sequence
have a $4$-cut. By~\eqref{count} and the estimate following
Theorem~\ref{edge}, the largest admissible set has size $o(n)$, so
\eqref{refined} gives $t\to\infty$ and $t=o(n)$.

Does there exist a constant $c>0$ such that in every
$4$-connected planar graph of minimum degree at least five the
number of lengths $k$ with $c_k(G)\ge2^{cn}$ tends to infinity
with the order $n$ of the graph?

\medskip\noindent\textbf{AI statement.}
I used ChatGPT to help develop and check the proofs and to prepare the manuscript.

\clearpage
\phantomsection

\end{document}